\documentclass[11pt,twoside]{article}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,txfonts,indentfirst}
\usepackage[a4paper,textwidth=15cm,textheight=24.129cm,headheight=14pt,headsep=18pt]{geometry}
\usepackage{xcolor,needspace}
\definecolor{navy}{RGB}{15,57,152}
\usepackage[hyperfootnotes=false]{hyperref}
\hypersetup{colorlinks=true,linkcolor=navy,citecolor=navy,urlcolor=navy,linktoc=all,
pdftitle={Wiener's lemma along subsequences and spectra of good sequences},
pdfauthor={Ziming Wang},pdfsubject={Fourier coefficients and joint distributions of rotations}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\newcommand{\T}{\mathbb T}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}

\newcommand{\ind}{\mathbf 1}

\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\N}{\mathbb N}

\newcommand{\re}{\operatorname{Re}}
\newcommand{\Cant}{\mathcal C}
\newcommand{\K}{\mathcal K}
\newcommand{\seq}{\mathcal S}
\newcommand{\wm}{\mathcal W}
\newcommand{\dd}{\mathcal D}
\allowdisplaybreaks[1]
\title{\bfseries Wiener's lemma along subsequences\\ and spectra of good sequences}
\author{Ziming Wang\thanks{E-mail: \texttt{Zimingwang@bupt.edu.cn}.}}
\date{}
\begin{document}
\maketitle
\vspace{-0.8cm}
\begingroup
\renewcommand{\thefootnote}{}
\endgroup
\begin{center}
\begin{minipage}{13cm}
\small\textbf{Abstract}\quad
We characterize the increasing sequences of positive integers along which
the Fourier coefficients of every atomless measure on the circle have
vanishing mean square. The criterion is that the minimum modulus of the
normalized exponential sums tend to zero on every nonempty perfect set.
For good sequences this amounts to countability of the spectrum. A further
condition on visits to Bohr neighborhoods characterizes when decay detects
the absence of atoms. These results, a test for individual measures and two
examples answer Questions~3.12 and~2.7 of Cuny, Eisner and Farkas \cite{CEF}.
We also prescribe joint laws of rotations on a Cantor set and prove complete
coanalyticity of the decay property within a compact family of good sequences.
\end{minipage}
\end{center}
\begingroup
\small
\linespread{0.94}\selectfont
\tableofcontents
\endgroup

\section{Introduction}
\subsection{Background and motivation}
Let $S=(k_n)_{n\ge1}$ be a strictly increasing sequence of positive integers. For a finite
complex Borel measure $\mu$ on $\T=\R/\Z$, write
$$
 e(t)=\exp(2\pi i t),\quad
 \widehat\mu(k)=\int_{\T}e(kt)\,d\mu(t),\quad
 W_N(S,\mu)=\frac1N\sum_{n=1}^N|\widehat\mu(k_n)|^2 .
$$
Wiener's lemma gives
\begin{equation}\label{classical}
 \lim_{N\to\infty}W_N(\N,\mu)=\sum_{t\in\T}|\mu(\{t\})|^2 .
\end{equation}
To see what changes on replacing $\N$ by $S$, write
$$
 a_N(t)=\frac1N\sum_{n=1}^N e(k_nt),\quad
 W_N(S,\mu)=\int_{\T^2}a_N(t-u)\,d\mu(t)\,d\overline{\mu}(u).
$$
For the positive integers the kernel tends pointwise to $\ind_{\{0\}}$.
Only the diagonal contributes to the limit, giving \eqref{classical}.
The conclusion that the mean square tends to zero precisely when $\mu$
has no atoms involves two distinct properties of the sampling sequence.

Cuny, Eisner and Farkas \cite[Question~3.12]{CEF} ask when decay holds for
a given continuous measure, when it holds for every continuous measure and
when it characterizes continuity. Here and below a continuous measure is one
without atoms. Let $\wm$ consist of the sequences for which every continuous
measure gives decay. Let $\dd$ consist of those for which decay is equivalent
to continuity for every finite complex measure. The odd integers belong to
$\wm$, since their first $N$ terms give a mean square at most twice the mean
over the first $2N$ integers. They do not belong to $\dd$, since the Fourier
transform of $(\delta_0+\delta_{1/2})/2$ vanishes at every odd integer.

Call $S$ \emph{good} when $c(t)=\lim_N a_N(t)$ exists at every point of $\T$.
Its spectrum is $\Lambda_S=\{t:c(t)\ne0\}$. In this case the integral formula
passes to the limit by dominated convergence. Cuny, Eisner and Farkas
\cite[Proposition~2.6 and Theorem~2.10]{CEF} deduced that countability of
$\Lambda_S$ suffices for membership in $\wm$. Schulte \cite{Schulte}
treats a corresponding limit formula for averages against sequences of
probability measures on locally compact abelian groups. For counting
averages on $\Z$ his limiting kernel, when defined everywhere, is $c$.

Cuny and Parreau \cite[Theorems~1.2 and~1.4, Proposition~1.5]{CP}
constructed good sequences with uncountable spectrum. They explained how
uncountability leads to a continuous measure with positive limiting mean
square and also gave explicit examples. For general $S$, the functions
$a_N$ may fail to converge at uncountably many points. Our criterion uses
a single perfect set and a subsequence of indices along which all the
points of that set witness failure of decay. In particular, the measure
that detects failure can be supported on a Cantor set of Hausdorff dimension
zero.

The spectrum of a good sequence also records the distribution of rotations.
For $\alpha\in\T$ let $\lambda_{S,\alpha}$ be the weak limit of
$N^{-1}\sum_{n\le N}\delta_{k_n\alpha}$. Trigonometric approximation gives
existence and $\widehat\lambda_{S,\alpha}(l)=c(l\alpha)$. Lesigne, Quas,
Rosenblatt and Wierdl \cite{LQRW} realized absolutely continuous laws at a
prescribed irrational rotation. Lesigne and Wierdl \cite[Theorem~2]{LW}
extended this result to Rajchman probabilities, whose Fourier coefficients
tend to zero at infinity. We construct an independent Cantor set of angles
on which one sequence realizes prescribed joint laws at all finite tuples
of distinct angles. The dependence of the sequence on a compact subset of
the Cantor set will allow us to determine the descriptive complexity of
$\wm$ and $\dd$.

\subsection{Main results}
A perfect set is a closed set without isolated points. The first theorem
applies to every strictly increasing sequence of positive integers, without
any assumption on its growth or on pointwise convergence of $a_N$.
\begin{theorem}\label{universal}
The following are equivalent.
\begin{enumerate}
\item $S\in\wm$.
\item $W_N(S,\nu)\to0$ for every continuous probability $\nu$ supported on a
Cantor set of Hausdorff dimension zero.
\item For each nonempty perfect $F\subset\T$,
\begin{equation}\label{perfect}
                 \lim_{N\to\infty}\min_{t\in F}|a_N(t)|=0 .
\end{equation}
\item For every infinite $I\subset\N$, the set
$$
  \{t\in\T:\liminf_{N\to\infty,\ N\in I}|a_N(t)|>0\}
$$
is countable.
\end{enumerate}
In particular, a good sequence belongs to $\wm$ if and only if its spectrum is countable.
\end{theorem}

To detect a nonzero atomic part, consider the visits of the sequence to
neighborhoods in the Bohr topology of $\Z$. A basic neighborhood of $b\in\Z$ is
$$
 U(b,\boldsymbol\alpha,\epsilon)
 =\{l\in\Z:\max_{1\le i\le r}\|(l-b)\alpha_i\|_{\T}<\epsilon\},
 \quad \boldsymbol\alpha\in\T^r,\quad\epsilon>0 .
$$
Here $\|t\|_{\T}$ is distance to the nearest integer.
\begin{theorem}\label{detect}
Let $S\in\wm$. Then $S\in\dd$ if and only if for every basic neighborhood $U$
the set $\{n:k_n\in U\}$ has positive upper density.
For the analogous equivalence restricted to positive measures, it suffices and is
necessary to test all basic neighborhoods of $0$.
\end{theorem}

Proposition~\ref{individual} below treats individual measures. For any fixed
positive finite measure $\sigma$ we find a single weakly compact set in
$L^2(\sigma)$ whose annihilator in $L^1(\sigma)$ consists exactly of the densities
$h$ with $W_N(S,h\sigma)\to0$. We also answer Question~2.7 of \cite{CEF}.
Convergence of $W_N$ for all probability measures need not imply goodness.
There are good sequences with $\re c(t)=0$ for all $t\ne0$ and with some
$c(t)\ne0$ off the origin.

Give the space $\seq$ of strictly increasing sequences of positive integers its
coordinate topology. Write $\Cant=\{0,1\}^{\N}$ and let $\K(\Cant)$ be its
space of nonempty compact subsets with the Hausdorff metric.
\begin{theorem}\label{realize}
Let $\omega(n)\to\infty$ and $0\le\rho<1$. There is a continuous injection
$x:\Cant\to\T$ with integrally independent image having the following property.
For every Rajchman probability $\nu$ on $\T$ there is a continuous map
$K\mapsto S_K$ from $\K(\Cant)$ to $\seq$ such that each $S_K=(k_n)$ is good,
$k_{n+1}-k_n\to\infty$, and for all sufficiently large $n$,
\begin{equation}\label{spacing}
 k_{n+1}-k_n\le\omega(n),\quad k_n\le n\omega(n).
\end{equation}
Its limit $c_K$ is given by $c_K(0)=1$ and
\begin{equation}\label{spectrum}
 c_K(t)=(1-\rho)\prod_{i=1}^r\widehat\nu(l_i)
 \quad\text{if }\quad t=\sum_{i=1}^r l_i x(y_i)
\end{equation}
for $r\ge1$, distinct $y_i\in K$ and $l_i\in\Z\setminus\{0\}$.
At all remaining points $c_K(t)=0$. For every finite complex measure $\mu$,
\begin{equation}\label{lower}
            \lim_N W_N(S_K,\mu)\ge \rho\sum_t|\mu(\{t\})|^2.
\end{equation}
If $\nu$ differs from Haar measure, the map $K\mapsto S_K$ is an embedding.
\end{theorem}

By integral independence we mean that no nontrivial finite integer combination of
distinct points is zero in $\T$. Thus \eqref{spectrum} is unambiguous. For every
finite tuple of distinct $y_i\in K$ the joint distribution of
$(k_n x(y_i))_{i=1}^r$ tends to
$\rho\,dt^{\otimes r}+(1-\rho)\nu^{\otimes r}$, by testing all characters of $\T^r$.
In particular, for $\rho=0$ the limiting coordinates are independent with law $\nu$.

\begin{theorem}\label{complexity}
Both $\wm$ and $\dd$ are complete coanalytic subsets of $\seq$.
For each $\omega(n)\to\infty$ there is a compact family of good sequences
with gaps tending to infinity and satisfying \eqref{spacing} on which the two
classes coincide and are still complete coanalytic relative to the family.
\end{theorem}
The term complete coanalytic means that the class is coanalytic and every
coanalytic subset of Baire space is its inverse image under a continuous map.
In particular neither test defines a Borel set of sequences.

\subsection{Organization}
Section~\ref{criteria} proves the decay and detection criteria.
Section~\ref{probability} treats the distinction between real and complex measures.
Section~\ref{construction} proves Theorem~\ref{realize} by sampling trigonometric
polynomials on consecutive intervals. Section~\ref{descriptive} proves
Theorem~\ref{complexity}. Section~\ref{limits} gives an obstruction to
representing a continuous probability at even one irrational point.

\subsection{Notation}
We use the following conventions.
\begin{itemize}
\item Haar measure $dt$ on the circle has mass one. We write $\widetilde\mu$
for the image of $\overline\mu$ under $t\mapsto-t$.
\item Upper density refers to $\limsup_{N\to\infty}N^{-1}|E\cap[1,N]|$ for
$E\subset\N$. Visits in Theorem~\ref{detect} are counted by indices in $S$.
\item We write $A\lesssim B$ when $A\le CB$ for an absolute constant $C$.
A subscript indicates an allowed dependence. A Cantor set is a space
homeomorphic to $\Cant$.
\end{itemize}

\section{Three criteria for decay}\label{criteria}
\subsection{A perfect set on which many sums are large}
We first pass from a lower bound in integral to a uniform lower bound on a single
compact set. The measure witnessing failure of decay may change in this step.

\begin{lemma}\label{fusion}
Let $\tau$ be a continuous probability on a compact metric space $X$, and let
$g_j:X\to\C$ be continuous functions with $|g_j|\le1$. If
$\limsup_j\int|g_j|\,d\tau>0$, there are a Cantor set $F\subset X$ of
Hausdorff dimension zero, a subsequence $j_k$, a number $b>0$ and
$\zeta\in\{1,-1,i,-i\}$ such that
$$
                 \re(\zeta g_{j_k}(t))>b\quad(t\in F,\ k\ge1).
$$
\end{lemma}
\begin{proof}
Choose $\delta>0$ such that $\int |g_j|\,d\tau>2\delta$ for infinitely many $j$.
Then $\tau\{|g_j|>\delta\}>\delta$ for these $j$. The four possible rotations
show that, on a subsequence and for one fixed $\zeta$, the open sets
$U_j=\{\re(\zeta g_j)>\delta/2\}$ have measure at least $\delta/4$.
Pass to a further subsequence along which $\ind_{U_j}$ converges weakly in
$L^2(\tau)$ to $w$. We have $0\le w\le1$ and $\int w\,d\tau\ge\delta/4$.
The measure $\lambda=w\tau$ is continuous. For any open $V$ of positive
$\lambda$-measure,
$$
             \lambda(V\cap U_j)\longrightarrow\int_V w^2\,d\tau>0 .
$$
The test function here is $w\ind_V$. In particular, a common $j$ can be used for
any finite list of such open sets.

Start with $X$ and choose $j_k>j_{k-1}$ so that $U_{j_k}$ meets each open set
at level $k-1$ in positive $\lambda$-measure. Inside each intersection choose two
open sets of positive $\lambda$-measure with disjoint closures contained in that
intersection and with diameters at most $2^{-k^2}$. Indeed, each intersection
contains two distinct points of the support of $\lambda$. The intersection of
the successive unions of closures is homeomorphic to $\Cant$ by following
branches. Its Hausdorff dimension is zero since $2^k2^{-s k^2}\to0$ for each
$s>0$. The containment of the closures gives the assertion with $b=\delta/2$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{universal}]
The first assertion implies the second. Suppose that (iii) fails. A nonempty
perfect compact metric space supports a continuous probability. One can take
the image of the fair product probability on a Cantor subset constructed by
successively splitting open sets. With such a probability on $F$, failure of
\eqref{perfect} gives the hypothesis of Lemma~\ref{fusion} for the functions
$a_N$. For any continuous probability $\nu$ on the resulting Cantor set,
Cauchy--Schwarz gives
\begin{equation}\label{test}
        W_{N_j}(S,\nu)\ge\left|\int a_{N_j}\,d\nu\right|^2\ge b^2 .
\end{equation}
This contradicts (ii).

If (iv) fails, its uncountable set is the union over $l,m\ge1$ of the closed sets
$\bigcap_{N\in I,\ N\ge m}\{|a_N|\ge1/l\}$. One of them is uncountable and contains
a nonempty perfect subset by the Cantor--Bendixson theorem. This contradicts (iii).

Finally, suppose that $W_N(S,\mu)$ fails to tend to zero for some continuous
$\mu$, normalized to have total variation one. Then
\begin{equation}\label{integral}
 W_N(S,\mu)=\int a_N\,d(\mu*\widetilde\mu)
             \le \int |a_N|\,d(|\mu|*\widetilde{|\mu|}).
\end{equation}
The probability on the right has no atoms since every translate of a singleton
has $|\mu|$-measure zero. Lemma~\ref{fusion} now contradicts (iv). For a good
sequence every set in (iv) is precisely $\Lambda_S$.
\end{proof}

The same argument proves a useful equivalent condition,
$$
 S\in\wm\quad\Longleftrightarrow\quad
 \int|a_N|\,d\tau\longrightarrow0
 \quad\text{for every continuous probability }\tau .
$$
Indeed, if the integrals fail to tend to zero for one $\tau$, Lemma~\ref{fusion}
selects a fixed rotation and a common subsequence on a Cantor set. Equation
\eqref{test} then contradicts $S\in\wm$. Conversely, take
$\tau=|\mu|*\widetilde{|\mu|}$ for a continuous measure of total variation
one and apply \eqref{integral}.

\subsection{Testing a fixed measure}
For a positive measure $\sigma$ let $B_\sigma$ be the set of $v\in L^2(\sigma)$
with $|v|\le1$ almost everywhere, equipped with the weak topology of $L^2(\sigma)$.
This is compact since it is bounded, convex and norm closed. Let $R_\sigma(S)$
consist of those $v\in B_\sigma$ for which
$$
 \{n:e(k_n\cdot)\in V\}\quad\text{has positive upper density}
$$
for every neighborhood $V$ of $v$. Its complement is the union of the open sets visited with upper density
zero. In particular $R_\sigma(S)$ is compact, and depends only on the sequence
and the reference measure. In testing a neighborhood one may use finitely
many trigonometric polynomials. Indeed, approximating an $L^2$ test function
in norm changes the pairing by at most the approximation error times
$\sigma(\T)^{1/2}$, uniformly on $B_\sigma$.

\begin{proposition}\label{individual}
For every $h\in L^1(\sigma)$,
\begin{equation}\label{annihilator}
 W_N(S,h\sigma)\to0\quad\Longleftrightarrow\quad
               \int hv\,d\sigma=0\quad(v\in R_\sigma(S)).
\end{equation}
Decay holds for all $h\in L^1(\sigma)$ if and only if it holds for the densities
$e(m\cdot)$, $m\in\Z$, or equivalently if $R_\sigma(S)\subset\{0\}$.
\end{proposition}
\begin{proof}
The functional $v\mapsto\int hv\,d\sigma$ is continuous on $B_\sigma$.
Indeed, approximation of $h$ in $L^1$ by bounded functions gives uniform
approximation of this functional by weakly continuous ones.
If the functional vanishes on $R_\sigma(S)$, the set where its modulus is at
least $\epsilon>0$ is compact and disjoint from $R_\sigma(S)$. It has a
finite cover by neighborhoods visited with upper density zero. Boundedness by
$\|h\|_1$ proves decay. If the functional is nonzero at a point of $R_\sigma(S)$,
its modulus is bounded below by a positive number on a neighborhood visited with
positive upper density. More precisely, if the functional has modulus at
least $b>0$ there and the upper density of visits is $\theta$, then
$\limsup_N W_N(S,h\sigma)\ge b^2\theta$.
The last assertion follows by uniqueness of Fourier coefficients of $v\sigma$.
\end{proof}

In particular, \eqref{annihilator} applies to an individual complex $\mu$ by
taking $\sigma=|\mu|$ and its polar density $h$. It also tests all measures
absolutely continuous with respect to a given continuous $\sigma$ by looking
only at the integer translates of $S$ for that one measure.

\subsection{The atomic part}
\begin{proof}[Proof of Theorem~\ref{detect}]
Write $\mu=\mu_a+\mu_c$ as the sum of its atomic and continuous parts.
The triangle inequality for the normalized Euclidean norm gives
$$
 \left|\sqrt{W_N(S,\mu)}-\sqrt{W_N(S,\mu_a)}\right|
          \le\sqrt{W_N(S,\mu_c)}\longrightarrow0 .
$$
For $\mu_a\ne0$, the absolutely convergent series
$\widehat\mu_a(l)=\sum_t\mu(\{t\})e(lt)$ is nonzero at some integer $b$
by Fourier uniqueness. If $\mu$ is positive we can take $b=0$.
Let $c=|\widehat\mu_a(b)|$. Retain atoms at $t_1,\ldots,t_r$ with omitted
variation below $c/8$. For $l\in U(b,(t_1,\ldots,t_r),\epsilon)$,
$$
 |\widehat\mu_a(l)-\widehat\mu_a(b)|
 \le c/4 + 2\pi\epsilon\sum_{i=1}^r|\mu(\{t_i\})| .
$$
Choose $\epsilon$ so that the right side is less than $c/2$. Positive
upper density of visits to this neighborhood precludes decay.

Conversely, suppose that the visits to $U(b,\boldsymbol\alpha,\epsilon)$ have
upper density zero. Choose a smooth function $G$ on $\T^r$ supported in the
open cube of radius $\epsilon$ about $b\boldsymbol\alpha$ with
$G(b\boldsymbol\alpha)>0$. Take the radius smaller if necessary so that the closure of the support
lies inside the prescribed neighborhood. Its absolutely convergent Fourier series
$G(z)=\sum_{q\in\Z^r}g_q e(q\cdot z)$ gives a finite atomic measure
$$
                 \eta=\sum_{q\in\Z^r}g_q\delta_{q\cdot\boldsymbol\alpha}
$$
with $\widehat\eta(l)=G(l\boldsymbol\alpha)$. Even if frequencies coincide,
$\widehat\eta(b)>0$, so this purely atomic measure is nonzero. Moreover,
$$
 W_N(S,\eta)\le\|G\|_\infty^2
 \frac{\#\{n\le N:k_n\in U(b,\boldsymbol\alpha,\epsilon)\}}{N}\longrightarrow0 .
$$ When $b=0$, take $G=H*\widetilde H$ for a nonzero smooth
function $H$ supported in the cube of radius $\epsilon/3$ about zero, where
$\widetilde H(z)=\overline{H(-z)}$. Then $g_q\ge0$ for every $q$ and
$\eta$ is positive.
\end{proof}

\section{Convergence for probability measures}\label{probability}
\subsection{Two questions about the real part}
In Question~2.7 of \cite{CEF}, the authors ask whether convergence of $W_N(S,\mu)$
for every probability forces $S$ to be good, and whether a good sequence can have
$\re c(t)=0$ off zero without $c$ vanishing there. The answers are negative and
positive, respectively. To see why the real part matters, note that for real
measures we may replace $a_N$ in \eqref{integral} by $\re a_N$. Conversely,
testing on $(\delta_0+\delta_t)/2$ recovers $\re a_N(t)$ from
$2W_N(S,\mu)-1$.

For the first question, let $k_n=3n+(-1)^j$ when $2^j\le n<2^{j+1}$.
These integers increase strictly. For $3t\ne0$ in $\T$, summing geometrically
on each block gives $a_N(t)=O_t(\log(2N)/N)$. At $t=\pm1/3$ the real part
is $-1/2$, whereas the imaginary part oscillates. Indeed, the means of the
signs up to $2^{j+1}-1$ are $(1-(-2)^{j+1})/(3(2^{j+1}-1))$. Hence the
real parts converge everywhere, whereas the imaginary parts at $1/3$ have
subsequential limits $\sqrt{3}/6$ and $-\sqrt{3}/6$. Dominated convergence
in the double integral gives convergence of $W_N$ for every probability.
As observed in \cite[Remark~2.8]{CEF}, the hypothesis for all finite
complex measures would imply goodness.

For the second question fix an irrational $\alpha$ and enumerate the positive
integers $l$ for which $\{l\alpha\}<1/2$, where braces denote fractional part.
The density is $1/2$. For the normalized exponential sums along this sequence,
$$
 c(t)=0\quad(t\notin\Z\alpha),\quad
 c(m\alpha)=2\int_0^{1/2}e(mu)\,du\quad(m\in\Z).
$$
For the first identity approximate $\ind_{[0,1/2)}$ by a trigonometric polynomial
in $L^1$. The absolute error is Riemann integrable, so equidistribution bounds
the limiting error of the weighted means over $1\le l\le M$ by the integral
of the absolute error. Each term in the approximating sum has zero mean by
geometric summation. Equidistribution gives the second identity directly.
For $m\ne0$ the integral with its factor two is
$(({-1})^m-1)/(\pi i m)$. Thus the real part vanishes off zero and
$c(\alpha)=2i/\pi$. In particular the empirical laws do not all converge
to Haar measure at irrational angles.

\subsection{A compact family with bounded discrepancy}
We give a stronger form of the first example. Besides proving the full identity
\eqref{classical} for real measures, we can keep the counting function within a
bounded distance of any prescribed linear function of slope strictly between
zero and one.
\begin{theorem}\label{real}
For $0<d<1$ there is a compact family $\mathcal L_d\subset\dd$ on which
$k_n=n/d+O_d(1)$ and
$$
            \lim_N W_N(S,\mu)=\sum_t|\mu(\{t\})|^2
                \quad\text{for every real measure }\mu.
$$
The good sequences form a complete coanalytic subset of $\mathcal L_d$.
Each sequence in $\mathcal L_d$ that is not good has an uncountable set of
frequencies of divergence of $a_N$.
\end{theorem}

We will use the same random variables for many choices of weights.
\begin{lemma}\label{rounding}
Let $\mathcal P$ be a family of sequences $p=(p_n)$ with
$\eta\le p_n\le1-\eta$ for a fixed $\eta>0$. Suppose the number of distinct
prefixes of length $M$ in $\mathcal P$ is at most $2M$. There are choices
$X_n(p)\in\{0,1\}$ depending only on $p_1,\ldots,p_n$ such that
$$
 \left|\sum_{n\le M}(X_n-p_n)\right|\le1,\quad
 \sup_{p\in\mathcal P,\ t\in\T}
       \left|\sum_{n\le M}(X_n-p_n)e(nt)\right|=o(M).
$$
\end{lemma}
\begin{proof}
Let $P_n=\sum_{l\le n}p_l$ and $r_n=\{P_n\}$, with $P_0=0$.
Construct a two-state process $B_0=0$, $B_n\in\{0,1\}$ with
$\Prob(B_n=1)=r_n$. If $r_{n-1}+p_n<1$, keep state 1 and switch from
0 to 1 with probability $p_n/(1-r_{n-1})$. Otherwise keep state 0 and
switch from 1 to 0 with probability $(1-p_n)/r_{n-1}$. These probabilities
belong to $[0,1]$, and the new probability of state 1 is respectively
$r_{n-1}+p_n$ and $r_{n-1}+p_n-1$. Use the same independent uniform
variables for each $p$, comparing the $n$th variable with the transition
probability of state 1. The increments $X_n$ of $\lfloor P_n\rfloor+B_n$
belong to $\{0,1\}$. In the first case the integer part is unchanged and
$B_n\ge B_{n-1}$. In the second case it increases by one and $B_n\le B_{n-1}$.
In both cases
$$
 X_n-p_n=(B_n-r_n)-(B_{n-1}-r_{n-1}).
$$
Taking expectations gives $\E X_n=p_n$. Summing gives the first bound,
since $|B_M-r_M|\le1$.

For fixed $M,t,p$, summation by parts gives
$$
 Z=\sum_{n\le M}(X_n-p_n)e(nt)
   =(B_M-r_M)e(Mt)+\sum_{n<M}(B_n-r_n)(e(nt)-e((n+1)t)).
$$
For the two possible old states the probabilities of the next state being 1
differ by $1-p_n/(1-r_{n-1})$ in the first case and by
$1-(1-p_n)/r_{n-1}$ in the second. Both differences lie in $[0,1-\eta]$.
The difference of the probabilities after two steps is the product of the
two one-step differences, by conditioning on the intermediate state. By iteration the two possible values of
$\E(B_n\mid B_j)$ differ by at most $(1-\eta)^{n-j}$ for $n\ge j$,
using the transition probabilities also for states of probability zero.
Thus in the martingale of conditional expectations of $Z$ obtained by
revealing the uniform variables in order, the $j$th difference has modulus
at most $2\sum_{n\ge j}(1-\eta)^{n-j}=2/\eta$.
For a real conditionally centered variable of modulus at most $b$, convexity
bounds its conditional exponential moment at $v$ by
$\cosh(vb)\le\exp(v^2b^2/2)$. Iteration, exponential Markov and optimization
in $v$ on the real and imaginary parts yield
$$
                  \Prob(|Z|>u)\le 4\exp(-c_\eta u^2/M).
$$
Use a grid of $M^2$ equally spaced frequencies and take the union over the
prefixes. The probability of failure at a grid point for at least one
prefix is at most $8M^3\exp(-c_\eta u^2/M)$ after summing over the grid.
With $u=C_\eta\sqrt{M\log(2M)}$ and $C_\eta$ sufficiently large, this
bound is summable in $M$. Since $|Z'(t)|\lesssim M^2$, the error
between a frequency and a nearest grid point is bounded. Fixing one outcome
given by Borel--Cantelli proves the lemma.
\end{proof}

\subsection{Coding the convergence of exponential sums}
\begin{proof}[Proof of Theorem~\ref{real}]
A tree $T$ on $\N$ is a subset of the finite words on $\N$ closed under initial
segments. A branch is an infinite word all of whose initial segments belong to
$T$. The space of trees is a closed subspace of the product of a copy of
$\{0,1\}$ for each finite word, hence compact. We construct the family by a
continuous map from this space.

Give the empty word one copy and a closed interval of positive length inside
$(1/8,1/4)$. Under each copy of a word $s$ place two copies of each immediate
successor of $s$. Enumerate the nonroot copies after their parents, for instance
by increasing sum of the entries of the word, breaking ties arbitrarily. For
copy $b$ choose a closed outer interval of radius $\delta_b>0$ centered at
$\alpha_b$ in the interior of its parent's inner interval. The interval at
the root serves as its inner interval. Require disjoint outer intervals for
siblings and leave room for later siblings. Only finitely many earlier
intervals have to be avoided at each step. Next choose integers $L_b,R_b$ with
$$
 L_b\ge 4(b+1)^2(R_{b-1}+\delta_b^{-1}+1),\quad
 R_b\ge(b+1)^2L_b,\quad R_0=0 .
$$
Give $b$ a concentric closed inner interval of positive radius at most
$\min(\delta_b/4,1/(bR_b))$. All the choices so far are independent of $T$.

Call a copy active when its word lies in $T$. Let $D_T$ consist of the points
in infinitely many active outer intervals. Such intervals containing one
point form a chain, and the point lies in the inner interval of every member
of the chain. Hence $D_T$ is empty for a tree without a branch. Each branch
produces a Cantor subset of $D_T$ by the two choices of copy at every step.

Write $a=\min(d,1-d)/4$ and $\eta=2a$. On each active block $L_b<n\le R_b$
define
$$
 p_n=d+a(\sin(2\pi n\alpha_b)-m_b),\quad
 m_b=\frac1{R_b-L_b}\sum_{L_b<l\le R_b}\sin(2\pi l\alpha_b).
$$
Elsewhere let $p_n=d$. We have $\eta\le p_n\le1-\eta$. Since
$\alpha_b\in(1/8,1/4)$, every partial sine sum in the block is bounded by an
absolute constant. Complete blocks contribute zero to the discrepancy.
Consequently, uniformly in $T$,
\begin{equation}\label{counting}
                   \sum_{n\le M}p_n=dM+O(1).
\end{equation}
The number of blocks meeting $[1,M]$ is at most $1+\log_2 M$.
Lemma~\ref{rounding} applies, and we take $S$ to enumerate the positions
where $X_n=1$. Equation \eqref{counting} proves $k_n=n/d+O_d(1)$.
For fixed $n$, the bound on $k_n$ gives a common finite interval in which
the first $n$ selected positions must occur. Their indicators depend only
on the finitely many coordinates of $T$ corresponding to blocks meeting
that interval. Hence the map from trees to increasing sequences is continuous.

Consider $M^{-1}\sum_{n\le M} (p_n-d)e(nt)$ at a fixed frequency.
For $L_b\le M\le R_b$, all preceding blocks contribute $O(R_{b-1}/L_b)$.
The correction by $m_b$ contributes $O(1/L_b)$. If $t$ belongs to neither
the outer interval of $b$ nor its reflection, the geometric sums at
$t\pm\alpha_b$ give a bound $O(1/(L_b\delta_b))$ for the sine term.
If $t\in D_T$ and belongs to the outer interval of an active $b$, then
$\|t-\alpha_b\|_{\T}\le1/(bR_b)$ and $t+\alpha_b$ stays away from zero.
Thus the sine term contributes
$$
       \frac{ia(M-L_b)}{2M}+O(1/b+1/L_b).
$$
Reflecting $t$ conjugates this expression. In a gap after $R_b$ the entire
normalized sum is the value at $R_b$ multiplied by $R_b/M$. We conclude
that the real parts of these normalized sums tend to zero everywhere.
Off $D_T\cup(-D_T)$ there are only finitely many exceptional active blocks.
On $D_T$ the values at $M=L_b$ tend to zero along the chain, while
those at $M=R_b$ tend to $ia/2$ since $L_b/R_b\to0$. The reflected
chain has limits zero and $-ia/2$. This identifies the divergence set.

By Lemma~\ref{rounding} the same conclusions hold with $p_n$ replaced by $X_n$.
To pass to $a_N$ take $N=\sum_{n\le M} X_n$ and divide the normalized sums
for $X_n$ by $N/M\to d$. Indeed, in passing from the weighted sums to the selected positions we use
$$
 a_N(t)=\frac{M}{N}\left(\frac{d}{M}\sum_{n\le M}e(nt)
       +\frac1M\sum_{n\le M}(p_n-d)e(nt)+o(1)\right).
$$
The error is uniform in $t$. As $M$ increases the count $N$ is unbounded
and increases by at most one, so every sufficiently large index occurs.
Hence $\re a_N(t)\to\ind_{\{0\}}(t)$ everywhere and goodness is equivalent
to the absence of a branch. Integration gives \eqref{classical} along $S$ for
every real measure. For any complex $\mu$, integration of the uniform error
in Lemma~\ref{rounding} against $\mu*\widetilde\mu$ gives
$$
 W_N(S,\mu)=\frac1N\sum_{n\le M}p_n|\widehat\mu(n)|^2+o(1).
$$
Since $\eta\le p_n\le1$, the lower and upper limits lie between $\eta/d$ and
$1/d$ times the right side of \eqref{classical}. This proves $S\in\dd$.
The remaining assertion on coanalyticity follows from the tree criterion
proved in Section~\ref{descriptive}.
\end{proof}

\section{Prescribing the spectrum}\label{construction}
\subsection{Sampling with two bounds on the gaps}
We use two lengths in each interval of integers. The shorter length prevents close
pairs and the longer one bounds the largest gap. The sampling argument is related
to the random selection from weights in \cite{LQRW,LW}. We require control of every
initial portion of each interval, with a constant independent of its location,
length and weights.

\begin{lemma}\label{sampling}
Let $j,L$ be positive integers with $L>4j$. Consider an interval of $B$
consecutive integers, where $L^4$ divides $B$. For prescribed real numbers
$0\le p_n\le U\le1/L$ on this interval, one can choose indicators $X_n$
such that each successive group of length $L^4$ in the partition contains a
selected point. Selected points are separated by more than $j$ and avoid
the first and last $j$ positions of the interval. On every prefix $J$ of
length $h\ge1$,
\begin{equation}\label{samplebound}
 \sup_{t\in\T}\left|\sum_{n\in J}(X_n-p_n)e(nt)\right|
 \le C h^{2/3}+2jU(h/L+1)+h/L^4+1
\end{equation}
with an absolute $C$.
\end{lemma}
\begin{proof}
Partition the interval into cells of length $L$. Suppress the first and last
$j$ probabilities in each cell, at a cost at most $2jU(h/L+1)$ on $J$.
Independently in each cell choose at most one point with the remaining
individual probabilities. Their sum is at most one, and the unused probability
corresponds to choosing no point.

For a fixed frequency, the centered sum on $J$ is a sum of at most $h$ independent
centered variables of modulus at most two, including a possible incomplete last
cell. The exponential moment estimate in Lemma~\ref{rounding} bounds the
probability of a deviation greater than $A h^{2/3}$ by
$4\exp(-c A^2 h^{1/3})$. After removing a common phase, the derivative of the
centered sum has modulus at most $2\pi h^2$. Use a grid of $h^2$ points
and choose $A$ so that $\sum_{h\ge1}4h^2\exp(-c A^2 h^{1/3})<1$.
One outcome then satisfies the bound for all prefixes and frequencies,
with the interpolation error absorbed in $C h^{2/3}$.

Finally, in each empty group of length $L^4$ insert a point in the interior
of one of its cells, avoiding the same margins. This last change costs at
most $h/L^4+1$ and preserves the separation.
\end{proof}

\subsection{Intervals and independent points}
We now prove Theorem~\ref{realize}. The point of the construction is to
separate the time scale on which frequencies can be distinguished from
the scale on which the selected integers approximate the prescribed weights.
We first choose the block lengths and a Cantor embedding independently of
the compact subset $K$ and the measure $\nu$. Only then will we choose
the weights inside each block.

Replacing $\omega(n)$ on a tail by $\inf_{r\ge n}\omega(r)$, which still
tends to infinity, we may suppose that $\omega$ is nondecreasing. At level $j\ge1$ write
$$
 m=m_j=2^j,\quad R_j=(1000m)^{4m},\quad
 L_0=1,\quad L_j=L_{j-1}R_j^2,\quad d_j=L_j^{-2},\quad d_0=1 .
$$
These numbers are fixed before choosing any intervals. Choose increasing integers
$H_0,H_1,\ldots$ so that for every $j\ge1$,
\begin{equation}\label{parameters}
 \begin{aligned}
 H_{j-1}&\ge (j/d_j)^6,\quad
 \omega(\lfloor d_j H_{j-1}/4\rfloor)\ge 10 L_j^4,\\
 H_j&\ge (j+1)^2 H_{j-1}/d_j,\quad
                  L_j^4\mid H_j-H_{j-1}.
 \end{aligned}
\end{equation}
At step $j$ impose also the first line for $j+1$. The lower bounds allow every
congruence in the second line.

For each binary word $s$ of length $j$ choose a closed arc $I_s$ of center $x_s$
and radius $1/(100m_j H_j)$. At level zero take $m_0=1$. Each arc will lie in
the interior of its parent's arc, siblings will be disjoint, and
for every nonzero integer vector $(a_s)_{|s|=j}$ with $|a_s|\le 2m_j+2$,
\begin{equation}\label{separation}
       \left\|\sum_{|s|=j}a_sx_s\right\|_{\T}
           \ge \Delta_j,\quad \Delta_j=(R_j H_{j-1})^{-1}.
\end{equation}
To see this, choose the $m$ centers independently and uniformly in the middle
halves of their parent arcs. Fix a vector and condition on all centers except
one with nonzero coefficient. Multiplication of a uniform point on an arc of
length $b$ by a nonzero integer gives density at most $1+1/b$ on the circle,
by counting overlapping copies of the stretched interval. The probability
of any failure is at most
$$
 (4m+5)^m\,2\Delta_j(1+100m H_{j-1})<1.
$$
For the middle halves the sampling arc has length at least
$1/(100mH_{j-1})$, so the displayed estimate is uniform in the level.
Indeed $4m+5\le 7m$ for $m\ge2$, and $R_j=(1000m)^{4m}$ absorbs both
the number of vectors and the factor $2(1+100m)$. The radius at level
$j$ divided by $\Delta_j$ is $R_jH_{j-1}/(100mH_j)$, bounded by
$R_jd_j/(100m(j+1)^2)$. This is less than $1/10$ and tends to zero.
The radius also lies below half the parent radius, which gives containment.
Applying \eqref{separation} to the difference of two unit vectors gives
disjointness.

For $y\in\Cant$ let $x(y)$ be the point belonging to all $I_{y|j}$, where
$y|j$ denotes the first $j$ digits. The map $x$ is continuous and injective.
For a fixed finite list of distinct paths and fixed nonzero integer coefficients,
their prefixes are distinct for large $j$. Replacing the limit points in their
linear combination by the centers incurs an error $O(1/(m_jH_j))=o(\Delta_j)$,
with the implied constant depending on the list. Equation \eqref{separation}
proves independence.

\subsection{Finite products and their frequencies}
For the given Rajchman probability $\nu$ write
$$
 F_j(u)=\sum_{|l|\le j} b_j(l)e(-lu),\quad
 b_j(l)=\left(1-\frac{|l|}{j+1}\right)\widehat\nu(l).
$$
This is the convolution of $\nu$ with the Fej\'er kernel. Hence
$0\le F_j\le j+1$ and $b_j(0)=1$. For each $K\in\K(\Cant)$ let $A_j$
be the set of words $s$ of length $j$ for which the corresponding cylinder
meets $K$. Use the weights
\begin{equation}\label{product}
     w_j(n)=\rho+(1-\rho)\prod_{s\in A_j} F_j(nx_s),\quad
     p_n=d_j w_j(n),\quad H_{j-1}<n\le H_j.
\end{equation}
Both $w_j(n)$ and the sum of the moduli of its expansion coefficients are
bounded by $V_j=(j+1)^m$, since $\sum_{|l|\le j}|b_j(l)|\le j+1$.
In particular $d_jV_j\le1/L_j$, since $j+1\le2^j=m$ and $L_j\ge R_j^2$.

In the expansion of $w_j(n)$ use the phase $e(-nz)$, where
$z=\sum_{s\in A_j} l_s x_s$ and $|l_s|\le j$. Include formal frequencies even if their
coefficient vanishes. Equation \eqref{separation} gives separation by $\Delta_j$. The coefficient $B_j(z)$ equals one
at zero and $(1-\rho)\prod_{s\in A_j} b_j(l_s)$ otherwise.
For fixed $t$ there is at most one such frequency $z$ with
$\|t-z\|_{\T}<\Delta_j/3$. Call it $z_j$ if it exists, with the convention
that its contribution below is zero when there is no such frequency.
On a prefix of length $h$ we have
\begin{equation}\label{geom}
 \sum_{H_{j-1}<n\le H_{j-1}+h} w_j(n)e(nt)
    = B_j(z_j)\sum_{H_{j-1}<n\le H_{j-1}+h} e(n(t-z_j))
                     +O(V_j/\Delta_j).
\end{equation}
Indeed the geometric sum for any other frequency has modulus at most
$3/(2\Delta_j)$.

Let $c_K$ be the proposed function in Theorem~\ref{realize}.
We prove that the first term on the right of \eqref{geom} equals
$h(c_K(t)+o(1))$, with the error uniform in $1\le h\le H_j-H_{j-1}$ for fixed
$t,K$. This holds at zero. If $t$ has the representation in \eqref{spectrum},
replace each $x(y_i)$ by $x_{y_i|j}$. For large $j$ this gives precisely $z_j$,
and $H_j\|t-z_j\|_{\T}=O_t(1/m_j)$. Its coefficient tends to the prescribed
product. Thus each term of the geometric sum tends to one uniformly in the block.

Suppose now that $t$ is outside the subgroup generated by $x(K)$.
The Rajchman property implies
\begin{equation}\label{raj}
    \sup_{l\ne0}|\widehat\nu(l)|<1,\quad
    \sup_{|l|\ge M}|\widehat\nu(l)|\longrightarrow0 .
\end{equation}
In fact, equality of the modulus to one at a nonzero integer would force a
character to be constant $\nu$-almost everywhere, with modulus one for the
coefficients at all its multiples. If $|B_j(z_j)|$ stays bounded below
by $\gamma>0$ along a subsequence, let $b$ denote the first supremum in
\eqref{raj}. With $r_j$ nonzero coefficients, the product has modulus at most
$b^{r_j}$. Moreover each nonconstant factor must itself have modulus at
least $\gamma$. Hence $r_j$ is bounded and the second estimate in
\eqref{raj} confines the indices to a finite set. Pass to a further subsequence with fixed
coefficient list, choosing for each participating word a path of $K$ in its cylinder.
By compactness the paths converge coordinatewise along another subsequence.
Since $\|t-z_j\|_{\T}\to0$, we obtain an integer combination representing $t$.
Some paths may have the same limit, in which case their coefficients add.
This contradiction proves the asserted estimate in all cases.

\subsection{All prefixes and the growth of the sequence}
For each pattern of cylinders $A_j$ fix one outcome of Lemma~\ref{sampling}
on $(H_{j-1},H_j]$ with $U=d_j V_j$ and $L=L_j$. Choose all positive integers
up to $H_0$. Write $P(M)=\sum_{n\le M}X_n$ and $P_j=P(H_j)$.
From \eqref{samplebound} and \eqref{geom} we obtain, for fixed $t,K$ and
uniformly over the prefixes $J$ of length $h$ in the $j$th block,
\begin{equation}\label{prefix}
 \sum_{n\in J}X_ne(nt)
     =d_j h\,c_K(t)+o(d_{j-1}H_{j-1}+d_j h).
\end{equation}
Here the error due to the other frequencies is controlled by
$$
 \frac{d_j V_j}{\Delta_j d_{j-1}H_{j-1}}
            = V_j R_j^{-3}\longrightarrow0.
$$
For the sampling error, the three bounds needed after division by
$d_j(H_{j-1}+h)$ are
$$
 \frac{C}{d_j H_{j-1}^{1/3}},\quad
 2j V_j(L_j^{-1}+H_{j-1}^{-1}),\quad
 L_j^{-2}+(d_j H_{j-1})^{-1}.
$$
For the first bound we used $h^{2/3}/(H_{j-1}+h)\le H_{j-1}^{-1/3}$,
and $1/(d_jH_{j-1}^{1/3})\le d_j/j^2$. In the second, $V_j\le m^m$
and $L_j\ge(1000m)^{8m}$. The last bound accounts for the inserted
points. All three bounds tend to zero. Since $d_{j-1}\ge d_j$, this
normalization also controls the error in \eqref{prefix}.
The small ratio $d_j/d_{j-1}$ allows the geometric sum error at the beginning
of a block to be compared with the number of points already chosen.

At $h=H_j-H_{j-1}$, the preceding blocks contribute at most
$H_{j-1}=o(d_j H_j)$. Thus \eqref{prefix} first gives
$P_j/(d_jH_j)\to1$ at $t=0$, and then the limit $c_K(t)$ for the means
ending at $P_j$. For $M=H_{j-1}+h$ add the estimate at the previous endpoint
to \eqref{prefix}. We get
\begin{equation}\label{allcounts}
 P(M)=(1+o(1))(d_{j-1}H_{j-1}+d_jh),\quad
 \frac1{P(M)}\sum_{n\le M}X_ne(nt)\longrightarrow c_K(t).
\end{equation}
Every index is attained, which proves goodness and \eqref{spectrum}.

Suppose that $k_n$ belongs to block $j$. Then $n=P(k_n)\ge d_j k_n/2$
for all large $j$. Two consecutive points in the block are separated by more
than $j$ and by at most $2L_j^4$. At a boundary the gap is at most
$L_{j-1}^4+L_j^4$ and tends to infinity by the margins in Lemma~\ref{sampling}.
For large $j$ the preceding index $n-1$ is at least $P_{j-1}\ge d_jH_{j-1}/4$.
Consequently $\omega(n-1)\ge10L_j^4$, which bounds the gap ending at
$k_n$, including a gap across a boundary. Also
$k_n/n\le 2/d_j=2L_j^2\le\omega(n)$. These are the two bounds in
\eqref{spacing}. Each finite output prefix is fixed by finitely many
patterns $A_j$, since each group has a selected point. Cylinder membership
in $A_j$ is a clopen condition on the compact set $K$, proving continuity.
If $\widehat\nu(l)\ne0$ for some $l\ne0$, then
$$
             y\in K\quad\Longleftrightarrow\quad c_K(lx(y))\ne0
$$
by independence on the whole Cantor space. This gives injectivity and hence
the embedding assertion by compactness.

\subsection{A lower bound for atoms}
The weighted sums in \eqref{geom}, divided by the full block length
$D_j=H_j-H_{j-1}$ and evaluated at $h=D_j$, converge pointwise to $c_K(t)$.
Indeed, the error is $O(V_j R_j H_{j-1}/D_j)=o(1)$ by \eqref{parameters}.
These functions are uniformly bounded by their values at zero, which tend to one.
Integration against $\mu*\widetilde\mu$ and dominated convergence yield
$$
 \lim_N W_N(S_K,\mu)
   =\int c_K\,d(\mu*\widetilde\mu)
   =\lim_j\frac1{D_j}\sum_{H_{j-1}<n\le H_j}w_j(n)|\widehat\mu(n)|^2 .
$$
The weights are bounded below by $\rho$. The unweighted block means of
$|\widehat\mu(n)|^2$ tend to the sum in \eqref{classical}, since
$H_{j-1}/H_j\to0$. This proves \eqref{lower} and completes the proof of
Theorem~\ref{realize}.

\section{The complexity of the three sequence classes}\label{descriptive}
\subsection{Upper bounds and trees}
We give details of the reductions to avoid any uniformity assumption on the
sets of bad frequencies. We use the terminology of \cite{Kechris}. An analytic
set in a Polish space is a projection of a Borel set in a product with another
Polish space, equivalently a projection of a closed set in the product with
$\N^\N$. A set is coanalytic if its complement is analytic.

Failure of goodness is witnessed by a $t\in\T$ for which $a_N(t)$ fails the
Cauchy criterion. This is a Borel relation in $(S,t)$. Similarly the complement
of $\wm$ is witnessed by a continuous probability with positive upper limit
of $W_N$, by Theorem~\ref{universal}. To test failure of membership in $\dd$
one may use four finite positive measures of mass at most one, combining them
as $\mu_1-\mu_2+i\mu_3-i\mu_4$ after a common rescaling. Their parameter
space is compact metrizable in the weak topology. The condition that the
resulting complex measure be continuous is Borel by \eqref{classical}.
Each $W_N$ depends continuously on the sequence and the four measures, so
both ways in which the detection equivalence can fail are Borel conditions
on these parameters. This gives all three coanalytic upper bounds.

Let $A$ be coanalytic in $\N^\N$ and write its complement
as the projection of a closed $F\subset\N^\N\times\N^\N$. For $z\in\N^\N$
define a tree
$$
             T_z=\{s:([z|_{|s|}]\times[s])\cap F\ne\varnothing\},
$$
where brackets denote cylinders. The map $z\mapsto T_z$ is continuous,
since membership of any $s$ depends on finitely many coordinates.
A path $y$ is a branch of $T_z$ exactly when $(z,y)\in F$, by closedness.
Thus $z\in A$ precisely when $T_z$ has no branch. Composing with the map
in the proof of Theorem~\ref{real} proves its complexity assertion.

\subsection{From trees to spectra}
We recall the reduction behind the countable compact set theorem of Hurewicz
\cite[Section~27]{Kechris}. To a tree $T$ associate a nonempty compact subset
$K_T$ of the binary Cantor space. For each $s=(s_1,\ldots,s_r)\in T$ and each
choice of $b_1,\ldots,b_r\in\{0,1\}$ use the binary string
$$
             1^{s_1}0b_1\,1^{s_2}0b_2\cdots1^{s_r}0b_r
$$
followed by ones forever. Include also the constant string of ones and take
the closure. Here $\N$ starts at 1. Whether a binary cylinder of length $L$
meets $K_T$ is determined by finitely many tree coordinates.
Indeed each completed run has length at most $L$. A final
unfinished run of ones can be continued with ones forever, and a final zero
marking the end of a run requires only the corresponding child to be present.
This proves continuity of $T\mapsto K_T$. An infinite code with infinitely
many completed runs determines a branch, because every completed finite
list must occur in $T$. Every branch permits all binary choices of the
$b_i$. Thus $K_T$ is countable exactly when $T$ has no branch.

\begin{proof}[Proof of Theorem~\ref{complexity}]
Use Theorem~\ref{realize} with $\rho=1/2$ and
$d\nu(u)=(1+\cos(2\pi u))\,du$. If $K$ is countable, its image generates
a countable group, so $S_K\in\wm$ by Theorem~\ref{universal}. The atomic
bound \eqref{lower} gives $S_K\in\dd$. If $K$ is uncountable, every
$x(y)$ with $y\in K$ belongs to the spectrum. More explicitly, for any
continuous probability $\sigma$ supported on $x(K)$ we have
$$
                   \lim_N W_N(S_K,\sigma)=1/8,
$$
since $c_K(t-u)=1/8$ for distinct $t,u\in x(K)$ and the diagonal has
zero product measure. Thus
$$
 T\text{ has no branch}\ \Longleftrightarrow\
 K_T\text{ is countable}\ \Longleftrightarrow\
 S_{K_T}\in\wm\ \Longleftrightarrow\ S_{K_T}\in\dd .
$$
For every coanalytic $A$ the map $z\mapsto S_{K_{T_z}}$ is continuous.
Its range lies in the fixed compact image of $\K(\Cant)$, and its inverse
images of both classes equal $A$. This proves the two lower bounds.
\end{proof}

\section{An obstruction to representation}\label{limits}
\subsection{A consequence of two earlier theorems}
Lesigne, Quas, Rosenblatt and Wierdl \cite{LQRW} asked whether each continuous
probability occurs as $\lambda_{S,\alpha}$ at some irrational $\alpha$ for some good
sequence $S$. Lesigne and Wierdl \cite[Question~4]{LW} ask this for non-Rajchman
continuous probabilities. A short argument using earlier results gives a negative answer. We include
it to isolate the obstruction at a single irrational rotation. Theorem~\ref{generic}
below shows that even the closed linear span of all represented laws, in
the Fourier supremum norm, misses an entire class of measures.

The necessary condition in \cite[Proposition~6]{LW} follows from the observation
that the limit $c$ of a good sequence is zero at every point of continuity.
Indeed, $\int|a_N|^2\,dt=1/N$ by orthogonality. Fatou's lemma gives $c=0$
almost everywhere. As a pointwise limit of continuous functions, $c$ has a dense
$G_\delta$ set of continuity points. Thus on a subarc of every open arc its modulus
is smaller than any given positive threshold.

By Badea and Grivaux \cite[Theorem~2.2]{BG}, for any $0<\delta<1/2$ there is a
continuous probability $\nu$ with
$$
                 \inf_{a,b\ge0}\widehat\nu(2^a3^b)>\delta
$$
and nonnegative Fourier coefficients. For every irrational $\alpha$, the points
$2^a3^b\alpha$ are dense by Furstenberg's theorem \cite{Fur}. Hence $c(2^a3^b\alpha)$
has zero as a limit point or takes the value zero, whereas
$\widehat\nu(2^a3^b)$ stays above $\delta$. This excludes every irrational point
for this one measure. Rational rotations can only give finitely supported laws.

\subsection{Separation from a closed linear span}
The connection between Bohr neighborhoods and the Fourier coefficients of
continuous measures has been studied by Saeki \cite{Saeki} and Griesmer \cite{G}.
We give the simultaneous approximation argument needed here, with the
probability chosen before the rotations. Write $\mathcal L$ for the closed
complex linear span in $\ell^\infty(\Z)$ of the sequences
$\widehat{\lambda}_{S,\alpha}$ over all good $S$ and all $\alpha\in\T$,
including rational $\alpha$.

\begin{theorem}\label{generic}
In the weak topology on circle probabilities there is a dense $G_\delta$ of
continuous probabilities $\nu$ of full support such that
\begin{equation}\label{distance}
     \operatorname{dist}_{\ell^\infty(\Z)}(\widehat{f\nu},\mathcal L)
                   =\|f\|_{L^1(\nu)}\quad(f\in L^1(\nu)).
\end{equation}
Every finite complex measure whose Fourier sequence belongs to $\mathcal L$
is singular with respect to each such $\nu$.
\end{theorem}

\begin{lemma}\label{simul}
For a dense $G_\delta$ of probabilities $\nu$ the following holds. Given
$\boldsymbol\alpha\in\T^r$, $\beta\in\overline{\Z\boldsymbol\alpha}$ and
a measurable $w$ of modulus one, there are positive integers $h_j\uparrow\infty$
such that
$$
 h_j\boldsymbol\alpha\to\beta,\quad
                 e(h_j\cdot)\to w\quad\text{in }L^2(\nu).
$$
\end{lemma}
\begin{proof}
For $r,k\ge1$, $m\in\Z$ and $\varphi$ in a countable uniformly dense set of real
continuous functions, require that for every $\boldsymbol\alpha\in\T^r$ some
integer $h\ge k$ satisfy
\begin{equation}\label{uniform}
 \|(h-m)\boldsymbol\alpha\|_{\T^r}<1/k,\quad
        \int|e(ht)-e(\varphi(t))|^2\,d\nu(t)<1/k ,
\end{equation}
where the first norm is the maximum of the coordinate distances to zero.
For each $h$ the inequalities define an open set in $(\boldsymbol\alpha,\nu)$,
since the integrand is continuous. Fix a measure satisfying the requirement.
Each $\boldsymbol\alpha$ then has a neighborhood on which a single $h$ works
for that measure and all sufficiently close measures. A finite subcover of
$\T^r$ leaves only finitely many neighborhoods of the measure to intersect.
This proves openness of the requirement with its universal quantifier.

In any nonempty weak neighborhood choose an equal-weight measure on $M$ points
$t_1,\ldots,t_M$ independent over the rationals together with 1 in real
representatives, where $4r/M<1/(2k)$. Such measures are obtained by rounding
the masses of a finite approximation and perturbing the points to avoid the
countably many rational relations. For each $\boldsymbol\alpha$ discard at most
$r$ of the points so that the others are independent modulo the rational span of
$1,\alpha_1,\ldots,\alpha_r$. Indeed, in $\R/\mathbb Q$ the span of their
original $M$ classes has dimension $M$, and passage to the quotient by the
span of the $\alpha_i$ decreases dimension by at most $r$.

For the remaining indices $I$, the sequence
$(h\boldsymbol\alpha,(ht_i)_{i\in I})$ is equidistributed on
$\overline{\Z\boldsymbol\alpha}\times\T^I$. A character involving the second
factor has irrational frequency by the choice of $I$. A nontrivial character
involving only the first factor is nontrivial on its generator. Geometric summation
and density of trigonometric polynomials prove the assertion.
Take $h\ge k$ approximating $m\boldsymbol\alpha$ and the target values
$\varphi(t_i)$ modulo one for $i\in I$. The discarded points cost at most $4r/M$,
so \eqref{uniform} holds. The approximating measure was independent of
$\boldsymbol\alpha$, proving density.

Take the countable intersection of these open dense sets. Approximate a measurable
argument of $w$ divided by $2\pi$ in $L^2(\nu)$ by the chosen real functions and
approximate $\beta$ by $m\boldsymbol\alpha$. At each step take $k$ larger than
the preceding $h$ and tending to infinity. This proves the lemma.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{generic}]
An atom at $t_0$ contradicts Lemma~\ref{simul} with
$\alpha_1=t_0$, $\beta=0$ and $w=-1$. Intersect the set there with the dense
open requirements that every member of a countable base of open arcs have
positive mass. Fix a resulting $\nu$.

Consider a finite family of represented laws $\mu_i=\lambda_{S_i,\alpha_i}$
and finitely many integer shifts $b$. Let $C=\overline{\Z\boldsymbol\alpha}$
and $C_0$ be its subgroup with all rational rotation coordinates equal to
zero. This subgroup is open and closed. Each irrational coordinate maps $C_0$
onto $\T$, since $C_0$ contains all multiples of $\boldsymbol\alpha$ by a
common denominator of the rational coordinates. The projection is open because
a continuous surjective homomorphism from a compact group to a Hausdorff group
is a quotient map and the saturation of an open set by its kernel is open.
Hence by Baire's theorem one may choose $\beta\in C_0$ such that
$\beta_i+b\alpha_i$ is a continuity point of $c_i=\lim_N a_N^{S_i}$ for every
irrational coordinate and each of the shifts. For every sequence with
$h_j\boldsymbol\alpha\to\beta$ we obtain
\begin{equation}\label{commonlimit}
 \widehat\mu_i(h_j+b)\longrightarrow
 \begin{cases}
 0 &\text{if }\alpha_i\text{ is irrational},\\
 \widehat\mu_i(b) &\text{if }\alpha_i\text{ is rational}.
 \end{cases}
\end{equation}
In the second case convergence of the rational coordinate is eventually equality.

Fix a finite sum $a=\sum_i z_i\widehat\mu_i$. Apply \eqref{commonlimit}
with the single shift $b=0$. Whenever $h_j\boldsymbol\alpha\to\beta$,
the value of $a(h_j)$ tends to $a_0=\sum_{\alpha_i\in\mathbb Q/\Z}z_i$.
In particular this limit is fixed before using Lemma~\ref{simul} to
choose the phases of the approximating characters. Choose a unit complex number $\xi$ opposite to $a_0$ if
$a_0\ne0$, and arbitrary otherwise. Apply Lemma~\ref{simul} with
$w=\xi\overline f/|f|$ where $f\ne0$, and $w=1$ elsewhere.
Truncating $f$ and using the uniform bound on the characters gives
$\widehat{f\nu}(h_j)\to\xi\|f\|_1$. Thus
$\|\widehat{f\nu}-a\|_\infty\ge\|f\|_1+|a_0|$.
Finite sums are dense in $\mathcal L$ by definition. The norm of
$\widehat{f\nu}$ is at most $\|f\|_1$, so taking the infimum and
including the zero sum proves \eqref{distance}.

If $\widehat\tau\in\mathcal L$, choose finite sums $a_j$ with
$\|\widehat\tau-a_j\|_\infty<1/j$. For each $j$ use \eqref{commonlimit} for its
finite family and shifts $|b|\le j$. Use the same target $\beta$ twice in
Lemma~\ref{simul}, with $w=1$ and $w=-1$. This gives integers $h_j^+,h_j^-$ with
$$
 \|e(h_j^\pm\cdot)\mp1\|_{L^2(\nu)}<1/j,\quad
 |a_j(h_j^++b)-a_j(h_j^-+b)|<1/j\quad(|b|\le j).
$$
Thus $D_j(t)=e(h_j^+t)-e(h_j^-t)$ satisfies
$\int e(bt)D_j(t)\,d\tau(t)\to0$ for each fixed integer $b$.
Since $|D_j|\le2$, density in $L^1(|\tau|)$ gives the same conclusion with
any fixed bounded Borel function in place of the character. Write
$\tau=f\nu+\tau_s$ with $\tau_s\perp\nu$. Test with $\overline f/|f|$ on the
nonzero set of $f$ outside a $\nu$-null carrier of $\tau_s$, and with zero elsewhere.
This gives $\int |f|D_j\,d\nu\to0$. On the other hand, $D_j\to2$ in $L^2(\nu)$.
For every $M>0$ we have
$$
 \left|\int |f|(D_j-2)\,d\nu\right|
 \le M\|D_j-2\|_{L^2(\nu)}
       +4\int_{\{|f|>M\}} |f|\,d\nu .
$$
Letting $j$ and then $M$ tend to infinity yields $2\int|f|\,d\nu=0$.
Thus $\tau=\tau_s$, as required.
\end{proof}

In particular, each of these continuous probabilities is at Fourier sup distance
one from the family of represented laws. The lower bound follows from
\eqref{distance} with $f=1$. For the upper bound use Haar measure,
represented by the positive integers at any irrational point.

\Needspace{10\baselineskip}
\medskip
\noindent\textbf{AI disclosure.} Codex assisted in developing, checking and writing
the arguments in this research draft. The author takes full responsibility for its contents.

\end{document}